\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,textwidth=151mm,textheight=231mm,centering]{geometry}
\usepackage{xcolor,enumitem,needspace}
\setlist{itemsep=1pt,topsep=4pt,leftmargin=2em}

\usepackage{etoolbox}
\setlist[enumerate]{label=\textup{(\arabic*)}}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\date{{\large Márton Hraboczki}\\[3pt]December 31, 2026}
\makeatletter
\def\@maketitle{%
  \thispagestyle{plain}
  \begingroup\centering
  {\fontsize{17}{21}\selectfont\bfseries\@title\par}
  \vskip 9pt
  {\normalsize\@date\par}
  \endgroup\vskip 14pt}
\def\ps@paper{\ps@plain
  \def\@evenhead{\normalfont\scriptsize\hfil\leftmark{}{}\hfil}%
  \def\@oddhead{\normalfont\scriptsize\hfil\rightmark{}{}\hfil}%
  \let\@mkboth\markboth}
\def\l@section{\@tocline{1}{0pt}{1pc}{2.25em}{}}
\renewcommand{\tocsection}[3]{%
  \makebox[1.45em][r]{\@ifnotempty{#2}{#2.}}\hspace{.8em}#3}
\renewcommand{\@secnumfont}{\bfseries}
\renewcommand{\section}{\@startsection{section}{1}{\z@}
  {-31pt plus -4pt minus -3pt}{12pt plus 2pt}
  {\normalfont\fontsize{14.8}{18}\selectfont\bfseries\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}
  {-24pt plus -3pt minus -2pt}{8pt}
  {\normalfont\fontsize{13}{16}\selectfont\bfseries\raggedright}}
\makeatother
\newenvironment{summarytext}
  {\par\begingroup\leftskip=1em\rightskip=1em
   \noindent\textbf{Abstract}\par\nobreak\vspace{4pt}\noindent\ignorespaces}
  {\par\vspace{11pt}\noindent\normalsize\textbf{AI disclosure}\par\nobreak\vspace{3pt}
   \noindent \AIStatement\par\endgroup}
\newtheoremstyle{result}{12pt}{7pt}{\itshape}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\newtheoremstyle{concept}{12pt}{7pt}{\normalfont}{}{\bfseries}{}{\newline}{\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\bfseries #3}}
\theoremstyle{result}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{concept}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{ques}[thm]{Question}

\theoremstyle{result}
\newtheorem{main}{Theorem}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\res}{\mathbin{\upharpoonright}}
\newcommand{\cf}{\operatorname{cf}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\allowdisplaybreaks
\pretocmd{\section}{\Needspace{10\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\AtBeginEnvironment{thebibliography}{\raggedright}
\newcommand{\markresult}[1]{\BeforeBeginEnvironment{#1}{\Needspace{5.7\baselineskip}}}
\forcsvlist{\markresult}{defn,lem,thm,prop,cor,ques,rem,main}
\BeforeBeginEnvironment{proof}{\Needspace{4.4\baselineskip}}

\newcommand{\metadata}[2]{%
\begingroup\small\leftskip=1em\rightskip=1em
\par\addvspace{11pt}\noindent\textit{MSC 2020.} #1\par
\smallskip\noindent\textit{Keywords.} #2\par
\endgroup}
\newcommand{\frontcontents}{%
\pdfbookmark[1]{Contents}{contents}
\begingroup\fontsize{10}{11.4}\selectfont
\hypersetup{linkcolor=black}\tableofcontents\endgroup
\clearpage}
\newcommand{\step}[1]{\par\Needspace{3.1\baselineskip}\addvspace{5pt}%
\noindent\emph{#1.}\enspace\ignorespaces}
\hypersetup{bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1,
pdflang={en}}
\newcommand{\AIStatement}{The proofs and the manuscript were developed using GPT-6.3. Claude was used for
critical review and local corrections.}
\newcommand{\proofat}[1]{\hyperref[proof:#1]{\normalfont\small\textit{(proof on p.~\pageref*{proof:#1})}}}
\newcommand{\proofstart}[1]{\par\Needspace{4\baselineskip}\phantomsection\label{proof:#1}}
\newcommand{\mainmark}[2]{\par\Needspace{5\baselineskip}\pdfbookmark[2]{Theorem #1. #2}{statement.#1}\nopagebreak}
\newtheorem*{cor*}{Corollary}
\newcommand{\la}{\lambda}
\newcommand{\Pow}{\mathcal P}
\newcommand{\OD}{\mathrm{OD}}
\newcommand{\HOD}{\mathrm{HOD}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Add}{\operatorname{Add}}
\newcommand{\crit}{\operatorname{crit}}
\newcommand{\forces}{\Vdash}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\Y}{\mathcal Y}

\newcommand{\one}{\mathbf 1}
\hypersetup{pdftitle={Cohen forcing and cover exacting cardinals},
 pdfsubject={Preservation and destruction of invariant covers by Cohen forcing},
 pdfkeywords={Cohen forcing, cover exacting cardinals, ordinal definability, HOD}}
\begin{document}
\title[Cohen forcing and cover exacting cardinals]{Cohen forcing and\\cover exacting cardinals}
\maketitle
\markboth{Cohen forcing and cover exacting cardinals}{Cohen forcing and cover exacting cardinals}

\begin{summarytext}
Adding a Cohen subset of $\la^+$ preserves exactingness of $\la$ but can
destroy $\la$-cover exactingness, relative to the consistency of the
latter. If $V=L[a]$ for $a\subseteq\la$ and $\la$ is exacting, every set
$Y$ of size at most $\la$ containing the generic $h$ satisfies
$\HOD(Y)=V[h]$ in the extension, where $\la^+$-cover exactingness holds.
Over every ground in which $\la$ is exacting we obtain $2^{\la^+}$
parameters, each preserving relative exactingness, any two of which
together define a full generic. The existence of such a family with no two
members in a common invariant set of size at most $\la$ is equiconsistent
with the existence of an exacting cardinal.
\end{summarytext}
\metadata{Primary 03E55. Secondary 03E35, 03E45.}
{Cohen forcing, cover exacting cardinals, ordinal definability, HOD.}
\frontcontents

\section{The preservation question}\label{s:intro}

Forcing with one Cohen subset of $\la^+$ preserves the exactingness of
$\la$ \cite[Proposition 2.18]{LPF}. What happens if we require the witnesses
to fix a small set containing an arbitrary prescribed object? We show that
the bound $\la$ can fail after this forcing, even in a model in which it
held before. In the same extension the bound $\la^+$ suffices.

A cardinal $\la$ is exacting \cite{ABL} if for each $r>\la$ there are
$X\prec V_r$ with $V_\la\cup\{\la\}\subseteq X$ and an elementary
$j:X\to V_r$ with $j(\la)=\la$ and $j\res\la\ne\mathrm{id}$. It is exacting
relative to a set $Y$ if for each $r>\max(\la,\rk Y)$ one can also require
$Y\in X$ and $j(Y)=Y$. See \cite[Proposition 6.2]{BG}
and \cite[Definitions 2.2--2.3]{LP}. Call $Y$ \emph{invariant} in this case.
Write $E(\la;Y)$ for relative exactingness, $E(\la)$ for exactingness, and put
\[
 C_\gamma(\la)\quad\Longleftrightarrow\quad
 \forall x\,\exists Y\ \bigl(x\in Y\ \wedge\ |Y|\le\gamma\ \wedge\ E(\la;Y)\bigr).
\]
Throughout the paper $\gamma$-cover exactingness means this fixed-set
formulation \cite[Proposition 3.4(2)]{GB}. We discuss the role of predicate
witnesses in Section~\ref{s:decode}. We work in $\ZFC$ except where a
choiceless inner model is specified. Put $\delta=\la^+$, $D=V_{\la+1}$ and
$A=\Pow(\la)$. We call a member of $A$ a \emph{word}. A \emph{small} set has
cardinality at most $\la$ in the universe under discussion. For a single set
parameter $a$ write $K_a=\HOD(a)$, with the superscript of the universe when
necessary. Its elements are hereditarily definable using ordinals and the
parameter $a$ as one object. No separate constants for the elements of $a$
are allowed.

Individual invariance is easy to obtain by symmetry. Its behavior under
pairing is more delicate. Must the unordered pair of two invariant sets
itself be invariant?

\mainmark{A}{Separate invariance}
\begin{main}[Separate invariance \proofat{A}]\label{A}
Over any $\ZFC$ ground with $E(\la)$, forcing with $\Add(\delta,1)$ produces
$2^\delta$ distinct sets $X_s\subseteq\Pow(\delta)$ of size $\delta$, each
invariant with $K_{X_s}\subseteq\HOD^V$. The unordered pair of any two
distinct members defines, with ordinal parameters, a full
$\Add(\delta,1)$-generic over the ground which generates the extension. In
particular the pair fails invariance. No assumption on the initial value of
$2^\la$ is needed.
\end{main}

To see how the separation arises, use one generic to add independent
subsets $h,a_\alpha$ of $\delta$ for $\alpha<\delta$, and compare
\[
 \{a_\alpha:\alpha<\delta\}\qquad\text{and}\qquad
 \{a_\alpha\triangle h:\alpha<\delta\}.
\]
The two names separately admit enough symmetries for invariance. Together the
sets determine $h$ as the unique translation between them. Theorem~\ref{A}
recovers even the order of the rows. The harder problem concerns a small set
containing $h$. A witness fixing this set might move $h$ to another member.

\mainmark{B}{Small sets containing the generic}
\begin{main}[Small sets containing the generic \proofat{B}]\label{B}
Suppose $V=L[a]$, $a\subseteq\la$, and $\la$ is exacting. In $B=V[h]$, for a
Cohen subset $h$ of $\delta$, every small $Y\ni h$ satisfies $K^B_Y=B$. For
distinct members $X_s,X_t$ of the family in Theorem~\ref{A}, the equality
$K^B_Y=B$ also holds for every small $Y$ satisfying either
$\{X_s,X_t\}\in Y$ or $\{X_s,X_t\}\subseteq Y$. In particular $C_\la(\la)$
fails, while $C_\delta(\la)$ holds.
\end{main}

\begin{cor*}
If the existence of a $\la$-cover exacting cardinal $\la$ is consistent, it
is consistent that some such $\la$ loses this property after adding a single
Cohen subset of $\la^+$.
\end{cor*}

The corollary follows by changing the ground before applying
Theorem~\ref{B} (Corollary~\ref{c:change}). The hypothesis is consistent
relative to I2 by \cite[Theorem 3.5]{GB}. It is open here whether the
consistency of exactingness alone gives a ground of the form required in
Theorem~\ref{B}. For the next result we can avoid that issue.

\mainmark{C}{Consistency strength}
\begin{main}[Consistency strength \proofat{C}]\label{C}
The following theories are equiconsistent over $\ZFC$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is an exacting cardinal.
\item There is an exacting $\la$ with $2^\la=\delta$, $2^\delta=\delta^+$
and $C_\delta(\la)$. There are $2^\delta$ distinct individually invariant sets
$X\subseteq\Pow(\delta)$ of size $\delta$, each with $K_X=\HOD$. For any two
distinct members $X,X'$ one has $K_{\{X,X'\}}$ equal to the universe. No
invariant set of at most $\la$ elements can contain $\{X,X'\}$ as an element,
or contain both $X$ and $X'$.
\end{enumerate}
\end{main}

The second clause is internal to the resulting universe. Its proof starts in
a Cohen extension of $L(V_{\la+1})$. If the pairs there do admit small covers,
a finite descent produces a small invariant family of well-orders. From this
family we build a different ground to which Theorem~\ref{B} applies.

The key step in Theorem~\ref{B} is to read a prescribed subset of $\la$
uniformly in the presence of as many as $\la$ competing inputs. Two successive
decisions at each stage of the reading procedure prevent a competing input
from changing the answer. This rules out a preassigned family of at most $\la$
small predicates, even when the member of that family may be chosen after the
height is known. The argument puts no restriction on a fully local choice from
an arbitrarily large collection.

\section{Relative exactingness and Cohen names}\label{s:names}

\subsection{Definable families of subsets of the low rank}

Let $\OD(Y)$ be the class of sets definable from ordinals and the single set
$Y$. By reflection such a definition can be evaluated in some $V_\eta$. We
shall often want a witness to fix the finitely many ordinals occurring in
it, including $\eta$. Code them by one ordinal $\alpha$ and let $\Delta$ be a
cardinal above everything in question. At the height
$\Delta+\omega\cdot(\alpha+1)$ both $\Delta$ and $\alpha$ can be recovered.
Indeed $\Delta$ is the last cardinal of this rank, and exactly the ordinals
$\Delta+\omega\cdot\beta$ with $\beta\le\alpha$ exist in it. Every witness at
such a height therefore fixes $\alpha$. We do not claim that these heights
are correct about statements other than the ones evaluated in $V_\eta$.

For most purposes a relative exacting embedding can be replaced by its
action on subsets of $V_\la$.

\begin{lem}[The parameter test]\label{l:param}
Let $\la$ be a limit cardinal with $|V_\la|=\la$. Then $E(\la;Y)$ holds if and
only if every nonempty $T\subseteq V_{\la+1}$ in $\OD(Y)$ contains $u,v$
admitting an elementary map
\[
        k:(V_\la,\in,u)\longrightarrow(V_\la,\in,v)
\]
moving an ordinal. If $E(\la;Y)$ holds then $E(\la;z)$ holds for every
$z\in\OD(Y)$ and $\la$ is regular in $\HOD(Y)$.
\end{lem}
\begin{proof}
Compare \cite[Proposition 6.2]{BG} and \cite[Theorem 3.4]{ABGL}. Suppose
$E(\la;Y)$ and let $T$ be as in the lemma. A witness $j:X\to V_r$ at a height
coding the definition of $T$ satisfies $T\in X$ and $j(T)=T$. Some $u\in T$
is in $X$, and $v=j(u)$ is again in $T$. Since $V_\la\subseteq X$ and
$j(V_\la)=V_\la$, we can take $k=j\res V_\la$.

Now assume the condition on families and let $r>\max(\la,\rk Y)$. We describe
elementary submodels of $V_r$ by subsets of $V_\la$. Take $H\prec V_r$ of size
$\la$ and a surjection $e:V_\la\to H$ under which the arguments
$\pair{0,x}$ name the elements $x\in V_\la$, while $\pair{1,0}$ names $\la$
and $\pair{1,1}$ names $Y$. The code of $(H,e)$ is the set of pairs
$(\varphi,\bar x)$ with $H\models\varphi(e(\bar x))$, where formulas are finite
objects of $V_\la$. By the downward L\"owenheim--Skolem theorem the family $T$
of all such codes is nonempty, and it is in $\OD(Y)$. Let $k$ be an elementary
map between the codes $u$ of $(H_u,e_u)$ and $v$ of $(H_v,e_v)$. Send
$e_u(x)$ to $e_v(k(x))$. By the formulas for equality this is a function, and
by the other formulas it is an elementary map of $H_u$ into $H_v\prec V_r$.
The named elements show that it extends $k$ and fixes $\la$ and $Y$. This is a
witness at $r$.

The assertion about $z$ is clear from the condition on families. Finally let
$c:\mu\to\la$ be cofinal in $\HOD(Y)$ with $\mu<\la$. By the same coding there
is a high witness which fixes $c$ and $\mu$. Let $k$ be its restriction to
$V_\la$. The critical sequence of $k$ has supremum $\la$. Otherwise the
supremum $\nu$ is fixed, because the sequence is an element of $V_\la$, and
$k\res V_{\nu+2}$ contradicts the rank form of Kunen's theorem
\cite[\S2.2]{LPF}. Hence no ordinal in $[\crit(k),\la)$ is fixed. It follows
that $\mu<\crit(k)$ and that all values of $c$ are fixed, so they are bounded
by $\crit(k)$. This is a contradiction.
\end{proof}

For an exacting cardinal the hypotheses on $\la$ in the lemma hold
automatically \cite[\S2]{ABL}. We have seen that the critical sequence is
cofinal in $\la$. Its members are inaccessible, by the derived measure and
elementarity, so $\cf(\la)=\omega$. A witness which fixes a given
$\alpha<\la$ is the identity below $\alpha$. We may therefore ask for
arbitrarily high critical points without changing the notion.

\subsection{Symmetries of a name}

Write $\PP=\Add(\delta,1)$. Conditions are binary partial functions on
$\delta$ of size $<\delta$, ordered by extension. We freely use
ordinal-definable reindexings of finitely many copies of finite powers of
$\delta$. Initial segments form a dense order. Descending sequences of length
less than $\delta$ have unions as lower bounds. Thus there are no new sequences
of ordinals of length at most $\la$, and in particular no new words. All ground
words occur as blocks of the generic by density. This gives $2^\la=\delta$ in
the extension, even if the old power set had larger cardinality.

For assertions about $D=V_{\la+1}$ we assume in addition that $|V_\la|=\la$ in
the ground. This holds if $\la$ is exacting. By induction on $\xi\le\la$ the
rank $V_\xi$ is the same in the extension, since a new subset of an earlier rank
would give a new subset of an ordinal at most $\la$. A ground enumeration of
$V_\la$ then shows that $D$ has no new members. Without the size assumption this
can fail. If $e$ is a ground injection of $\delta$ into some $V_\xi$ with
$\xi<\la$, the image under $e$ of the generic subset of $\delta$ is a new member
of $V_\la$.

\begin{lem}[A fixed name]\label{l:fixed}
Let a ground ordinal-definable name $\tau$ for a set be fixed, up to forced
equality, by a group of forcing automorphisms which can move any condition to
one compatible with any other. For the above Cohen forcing, every subset of an
ordinal definable from $\tau^G$ and ordinals is in $\OD^V$. If $|V_\la|=\la$ in
$V$, the same is true for subsets of $D$. Thus
$K^{V[G]}_{\tau^G}\subseteq\HOD^V$ and $E(\la;\tau^G)$ holds if $E(\la)$ held
in $V$.
\end{lem}
\begin{proof}
The underlying set has no new elements, in the case of $D$ by the assumption on
its size. For each checked element of it the top decides the fixed rank
definition of membership. Opposite decisions would be compatible after an
automorphism. Separation using the forcing relation gives the stated ground
definition. For hereditary definability use ordinal codes for well-founded
extensional relations on ordinals in the parameter model, and absoluteness of
collapse. For invariance use the ground test and the unchanged low structures.
This is the name version of \cite[Proposition 2.18]{LPF}.
\end{proof}

\begin{prop}[Finite families]\label{p:finite}
Suppose $\la$ is exacting in $V$. In the Cohen extension, for each finite
$n\ge2$ there are $n$ sets of rows such that every proper subsequence is
invariant but the full unordered family defines a Cohen factor $h$ and fails
invariance. For pairs one can obtain a family indexed by $\Pow(\delta)^V$ with
this property for every two different indices.
\end{prop}

Row permutations handle the first $n-1$ sets. A change of coordinates reduces
each proper subfamily to this case. Cancellation recovers $h$ from the
unordered collection.
\begin{proof}
Use generic bits for $h\subseteq\delta$ and for
$a^i_\alpha\subseteq\delta\times\delta$ for $1\le i<n$, $\alpha<\delta$. Put
$X_i=\{a^i_\alpha:\alpha<\delta\}$. Simultaneous permutations of $\alpha$ and
independent changes of the bits of $h$ fix the canonical name for the sequence
$\pair{X_i:1\le i<n}$. They make any two conditions compatible by moving the
fewer than $\delta$ row indices used by the first off those used by the second
and then correcting $h$. Apply Lemma~\ref{l:fixed}.

For the pair construction use one array, drop its superscript, and put
$X_s=\{a_\alpha\oplus(s\times h):\alpha<\delta\}$ for $s\in\Pow(\delta)^V$.
Here $\oplus$ denotes symmetric difference. The transformation
$a_\alpha\mapsto a_\alpha\oplus(s\times h)$ is an involution on the dense order
deciding the relevant $h$-bits. Thus the same conclusion holds for $X_s$,
without requiring $s$ to be ordinal definable. In the finite construction put
\[
     a^n_\alpha=(\{0\}\times h)\oplus\bigoplus_{1\le i<n}a^i_\alpha .
\]
Write $X_n=\{a^n_\alpha:\alpha<\delta\}$. At a used location decide all the bits
of the first $n-1$ arrays for that row and the relevant bit of $h$. Exchanging
any one of the first $n-1$ arrays with the last is an involution of this dense
order. Omit an array outside the chosen subsequence and exchange it with the
last if necessary. The first calculation, finite reindexing and parameter
transfer give invariance of the subsequence.

The original rows together with $\{0\}\times h$ are linearly independent over
$\mathbb F_2$. Every proposed nonempty finite sum can be made nonzero at a fresh
location, using first coordinate zero when necessary. In particular the $n$ sets
are distinct, including when $n=2$. For the pair construction, no nonempty
translate stabilizes $\{a_\alpha:\alpha<\delta\}$, since a fixed nonzero
difference of two rows has a unique unordered pair of indices. Thus for
$s\ne t$ the sets are distinct and the unique translation between them is
$(s\triangle t)\times h$. It determines $h$ by projecting to the second
coordinate.

For the $n$ sets, seek $r$ such that every element of each member can be
completed by one element from each other member to a sum of $r$. The diagonal
sums give $r=\{0\}\times h$. For any other candidate $r'$ the difference
$e=r\oplus r'$ has, for every $\alpha$, an expression
\[
   e=a^1_\alpha\oplus a^1_{\beta_n}\oplus
       \bigoplus_{1<i<n}(a^i_{\beta_i}\oplus a^i_{\beta_n}).
\]
If $e\ne0$, its unique reduced support involves index $\alpha$, whether
$\beta_n=\alpha$ or not. A finite support cannot do so for every $\alpha$. This
proves uniqueness.

Now $h$ codes every word on some interval, hence codes a cofinal map
$\omega\to\la$ with an ordinal parameter. Invariance of the full family
contradicts regularity in its parameter model.
\end{proof}

\begin{rem}[From one parameter to a cover]
The small-cover issue is separate. Recovering a cofinal map from the parameter
excludes invariance of the parameter itself. In an unordered small cover the
same formula applied to all members can give many different cofinal maps. One
must still deal with this ambiguity.
\end{rem}

\section{Recovering an ordered generic array from two sets}\label{s:array}

The proof of Theorem~\ref{A} will also be used over a ground without choice in
the proof of Theorem~\ref{C}. Start with an exacting cardinal in an outer $\ZFC$
universe $V$, let $T=L(D)$ over the transitive base, take the same Cohen generic
over $V$, and work in $B=T[g]$. For Theorem~\ref{A} itself simply put $T=V$ and
$B=V[g]$.

For $T=L(D)$ we spell out why the same argument applies. Compare
\cite[Proposition 2.17]{LPF}. The order has the same conditions in $T$ and $V$.
A bounded partial binary function on $\delta$ is coded by a well-order on a
subset of $\la$ with markings, and the codes are in $D$. The same applies after
the ordinal reindexings below. $\delta$ is still the successor in $B$ and there
are no new bounded subsets of $\delta$, by comparison with $V[g]$. The generic
enumerates the words by blocks. A word giving the membership relation on an
enumeration of $V_\la$ yields that enumeration by collapse. This enumerates $D$
as well. Every element of $L(D)$ is definable there from finitely many base
elements and ordinals. Since $L(D)$ is definable in $B$, evaluation of names
shows $B=\HOD^B(g)$, in particular choice. The ground low tests hold in $T$.
Their definitions relativize to $L(D)$ in $V$, and the ordinary maps are coded
in $D$.

Thus the top-condition proof of Lemma~\ref{l:fixed} works over $T$ too. In this
setting $\HOD^B=\HOD^T$ by the same top test in one direction and definability
of $T$ in the other.

\begin{thm}[Recovering the row labels]\label{t:array}
In either setting the conclusion of Theorem~\ref{A} holds in $B$ with $T$ as
ground. If $T=L(D)$, then for $s\ne t$
\[
     K^B_{X_s}=\HOD^B,\qquad K^B_{\{X_s,X_t\}}=B .
\]
Each of the two ordered generic arrays is definable from the unordered pair and
ordinals.
\end{thm}

One part of each row is left unchanged. This matches rows across the two sets.
The other part marks the index of a row whenever two tests disagree on one of
its words. Using all old tests on words supplies enough parameters without any
initial cardinal arithmetic assumption.

\proofstart{A}
\begin{proof}[Proof of Theorems~\ref{t:array} and \ref{A}]
Present $g$ as rows
\[
  (b_\alpha,c_\alpha)\quad(\alpha<\delta),\qquad
  b_\alpha:\delta\times\la\to2,\qquad c_\alpha:\delta^2\to2 .
\]
Write $w_{\alpha,\xi}=\{i<\la:b_\alpha(\xi,i)=1\}$. For each $\alpha$, all words
occur in this list, by density. The $b_\alpha$ are pairwise distinct, even after
any bounded set of coordinates is changed. Indeed for any two rows and any
prescribed bound one can force disagreement above it. Here boundedness uses a
fixed ordinal coding of the whole array. These dense sets belong to $T$.

\step{The family} For $s\in\Pow(A)^T$ put
\[
 c^s_\alpha(\zeta,\xi)=c_\alpha(\zeta,\xi)\oplus
   \bigl(\one_{\{\alpha\}}(\zeta)\,\one_s(w_{\alpha,\xi})\bigr),\qquad
 X_s=\{(b_\alpha,c^s_\alpha):\alpha<\delta\}.
\]
Each pair of binary functions in this display stands for one subset of
$\delta$, using fixed ordinal coding. Write $g_s$ for the ordered array.
Whenever a condition mentions a $c$-bit on the diagonal, complete its
associated word on the $b$-side. This requires at most $\la$ additional bits and
can be done by zeros in $T$. The formula is an order involution on this dense
suborder, since it leaves the words unchanged. Thus $g_s$ is generic with
$T[g_s]=B$. The canonical unordered set of rows has a name fixed by
permutations of the rows. A bounded permutation suffices to move any one
condition off another. In $T=L(D)$ one can move a bounded initial interval to a
disjoint interval of the same length. The fixed-name argument proves all
individual assertions.

\step{Recovery} Match the two sets by equality of $b$. For a matched row the set
\[
   \{\zeta<\delta:\exists\xi<\delta\ \
         c^s_\alpha(\zeta,\xi)\ne c^t_\alpha(\zeta,\xi)\}
\]
is exactly $\{\alpha\}$, since every row contains a word in $s\triangle t$. Thus
the two parameters are different and the index is obtained without knowing
either test. The result is an unordered pair of ordered arrays. To designate
either one, use one ordinal coordinate of disagreement and the desired bit.
Both arrays are now in the parameter HOD by ordinal coding. They each code all
words, so the pair cannot be invariant. When $T=L(D)$ each generates $B$ in HOD,
as explained above.

\step{The number of tests} In $T$ there is a surjection $A\to\delta\times\PP$ by
coding well-orders with markings on subsets of $\la$, and sending invalid codes
to a default value. For every subset of $\delta$ in $B$, a name gives the old
relation of pairs $(\xi,p)$ where $p$ forces a positive bit. Its inverse image
under the surjection is an element of $\Pow(A)^T$. It suffices for recovery
using the generic. This yields in $B$
\[
            2^\delta\le|\Pow(A)^T|\le2^\delta
\]
since $|A|^B=\delta$. Distinct tests have already been separated. The total
number of size-$\delta$ subsets of $\Pow(\delta)$ is at most
$(2^\delta)^\delta=2^\delta$.
\end{proof}

\begin{rem}[What is recovered]
In Proposition~\ref{p:finite} the recovered $h$ is a factor. In
Theorem~\ref{t:array} one recovers a full generic. Over arbitrary $V$, this does
not by itself put every ground object in the parameter HOD. In particular we do
not infer $K^B_{\{X_s,X_t\}}=B$ from $V[g_s]=B$ alone. The extra argument for
$T=L(D)$ is essential.
\end{rem}

\section{A uniform decoding argument for small predicates}\label{s:decode}

We prove more than the fixed-set obstruction. At a given $r>\la$ write $P_r(Y)$,
for $Y\subseteq V_r$, if an exacting witness at $r$ is elementary as
\[
       j:(X,\in,X\cap Y)\longrightarrow(V_r,\in,Y).
\]
Here $X\prec V_r$ is required in the pure language. We say that $Y$ \emph{serves}
$r$ if $Y\subseteq V_r$ and $P_r(Y)$ holds. For $G_\gamma(\la)$ each object must
belong to a single predicate of size at most $\gamma$ serving all $r>\la$ with
$Y\subseteq V_r$. A fixed invariant $Y$ works by fixing $r$ at a higher rank and
restricting, including when $Y\notin V_r$. In particular $C_\gamma(\la)$ implies
$G_\gamma(\la)$. We make no converse assumption. Compare the formulations in
\cite[Definitions 2.2--2.3 and Lemma 2.4(3)]{LP} and
\cite[Definition 2.6 and Proposition 3.4]{GB}.

For each object in Theorem~\ref{B} we will exclude even a family of at most $\la$
small predicates containing it, one of which serves each sufficiently high rank.
For separate entries, each predicate must contain all the entries. We do not
require the designated objects to be in the source of a witness.

\subsection{A sufficient hypothesis on the ground}

In this section $V$ satisfies $\ZFC$ and $B=V[G]$ for a Cohen forcing with
$\delta$ many bits, where $\delta=\la^+$. Let $h$ be all the generic bits in
their natural order or a specified factor of length $\delta$ under a ground
reindexing. Write $\mu=(2^\la)^V$ as an ordinal. Put
$I={}^{<\la}(\delta\times\delta)$. There are no new histories in $I$. Use the
following index set for two successive decisions.
\[
     J=(\{0\}\times\mu)\sqcup(\{1\}\times\mu\times\delta).
\]
Its elements are written $[0,\nu]$ and $[1,\nu,b]$.

\begin{defn}[The domination hypothesis]
We say that $V\subseteq B$ satisfies the domination condition at $\la$ if the
following holds.
\begin{equation}\tag{$*$}\label{eq:star}
\begin{minipage}{.8\textwidth}\centering
For every $H:J\times I\to\delta$ in $V$ there exist $w\in A$ and
$d\in\OD^B(w)$\\ such that $d:J\times I\to\delta$ and $H\le d$ pointwise.
\end{minipage}
\end{equation}
\end{defn}

\begin{lem}[Definable bounds in the ground]\label{l:star}
Every candidate $d$ as in \eqref{eq:star} is in $V$. The hypothesis holds
whenever there is $a\subseteq\la$ in $V$ with $\Pow(\delta)^V\subseteq L[a]$, in
particular if $V=L[a]$.
\end{lem}
\begin{proof}
For the first assertion use the top-condition test for the ordinal-definable
Cohen order with the word checked. All arguments in the graph are old and the
domain is the same. For the second, $L[a]$ contains all words and computes
$\delta$ correctly by well-order codes. In $L[a]$, $2^\la=\delta$ by the usual
condensation argument with the predicate below $\la+1$. A hull of size $\la$
containing $\la+1$ pointwise and a prescribed word collapses below the
successor, fixes the predicate and that word, and gives a level of $L[a]$ by
condensation above the predicate. Counting the levels below the successor gives
the bound. Hence $\mu=\delta$ in the ground. All histories are in $L[a]$ by
coding their graphs as subsets of $\delta$. There are $\delta$ of them there
since $\delta^\la=\delta$. A constructible enumeration relative to $a$ codes any
indicated $H$ by a subset of $\delta$, hence $H\in L[a]\subseteq\OD^B(a)$. Use
$d=H$.
\end{proof}

\begin{rem}[An alternative sufficient hypothesis]
A further sufficient condition is an inner model $W$ of $\ZFC$ in $V$ containing
all the words, with $V$ a $\delta$-chain condition forcing extension of $W$, such
that each set of $W$ is ordinal definable in $B$ from some word. Indeed $W$ has
the same $\delta$ and histories by coding. Take in $W$ a name and a condition
for the specified function $H$, treating $\mu$ as a fixed ordinal. At each
argument take the supremum of possible values below the condition. The chain
condition bounds each supremum strictly below $\delta$. The resulting function
in $W$ witnesses \eqref{eq:star}.
\end{rem}

For an unbounded $y\subseteq\delta$ let $f_y:\delta\to\delta$ be its increasing
enumeration. For binary functions we use the set of ones. For such a $y$ put
\[
     x_\rho(y)=\{j<\la:\rho+j\in y\}\qquad(\rho<\delta).
\]
Call $y$ \emph{universal} if these words exhaust $A$. This is an
ordinal-definable test in $B$, and $h$ satisfies it by density.

\begin{lem}[Common initial sets]\label{l:common}
Let $\Y$ be a small family of universal subsets of $\delta$ containing $h$. For
each $w\in A$ there is an ordinal $\beta<\delta$ such that
\[
     S=\{x_\rho(y):\rho<\beta\}\qquad(y\in\Y)
\]
is independent of $y$ and contains $w$. Moreover $S\in V$.
\end{lem}
\begin{proof}
For each ordered pair of enumerations take the function sending each index of
the first to the first occurrence of that word in the second. Intersect the
clubs of closure points of these at most $\la$ functions and go beyond an
occurrence of $w$ in $h$. The equality follows in both directions. The displayed
initial list for $h$ is old by closure, hence so is its range.
\end{proof}

\begin{prop}[A necessary condition for a family of predicates]\label{p:club}
Without assuming \eqref{eq:star}, suppose that at most $\la$ small predicates
containing $h$ serve all sufficiently high ranks. There are a club
$C\subseteq\delta$ and a continuous increasing chain $\pair{S_\beta:\beta\in C}$
of small ground subsets of $A$ with union $A$, such that every finite tuple of
these sets is jointly invariant in $B$. Every small subset of $A$ is included in
one of them. If a single small invariant set containing $h$ exists, the club and
the whole chain can be chosen jointly invariant.
\end{prop}
\begin{proof}
Trim the union of the predicates to its universal members. Let $C$ be the set of
all nonzero limit $\beta<\delta$ at which their initial sets in
Lemma~\ref{l:common} agree. It contains a club by the proof of that lemma and is
closed by taking unions. Call the common values $S_\beta$. The assertions about
size, continuity, ground membership and exhaustion follow by using $h$.
Regularity of $\delta$ gives the assertion for small subsets.

For any finite list of indices take a high rank coding this list, $\la$,
$\delta$ and an arbitrary requested lower height above the rank of the resulting
tuple. In the target a marked universal input exists. Pull one back using the
predicate that works here. The argument in the source and its image both lie in
the trimmed union, by pure inclusion and trace membership. Computing the tuple
of initial sets on either gives the same answer, so the tuple is fixed.
Restriction proves joint invariance. When one small invariant set is given, use
just its universal members. The entire construction is then ordinal definable
from that one set.
\end{proof}

\step{A ground test when $(2^\la)^V=\delta$} In this case let $u:\delta\to A$ be
any ground enumeration. If the proposed family exists in an extension, then
already in $V$ there is a club $C_0\subseteq\delta$ such that for every finite
tuple $\beta_0,\dots,\beta_{n-1}$ from $C_0$,
\[
   \one\forces E\bigl(\check\la;\pair{\check u[\check\beta_i]:i<n}\bigr).
\]
Here the notation inside the forcing relation designates the checked tuple of
ground initial images. Indeed intersect the club in Proposition~\ref{p:club}
with the club of agreement with $u$. Below a condition forcing the conclusion
for a name for this intersection, recursively construct in $V$ a descending
sequence of conditions of length $\delta$, each forcing membership of a strictly
increasing chosen ordinal in the club. At a limit below $\delta$ take a lower
bound and the supremum of the ordinals. Closedness forces its membership. Thus
the chosen ordinals form a club in $V$, and for each finite list a single
condition forces the asserted invariance. Homogeneity with checked parameters
upgrades that decision to the top condition. This does not claim that a single
condition puts the full ground club in the named club, or that invariance
reflects unconditionally from $B$ to $V$.

\subsection{Making the reading independent of the input}

\begin{lem}[Two choices at each stage]\label{l:choices}
Suppose $p$ forces that $\dot F:\delta\to\delta$ and $f_{\dot h}\le\dot F$. There
is $H:J\times I\to\delta$ in $V$ with the following property. For every
$d^*\in V$ of this type dominating $H$, form a table of pairs
$(b_{\nu j},t_{\nu j})$ for $\nu<\mu$, $j<\la$ by the recursion below. In every
generic extension through $p$ and for every word $x$, some $\nu<\mu$ satisfies
\begin{equation}\label{eq:read}
 x=\{j<\la:f_h(b_{\nu j})\ge t_{\nu j}\}
  =\{j<\la:F(b_{\nu j})\ge t_{\nu j}\}.
\end{equation}
The table is uniformly definable from $d^*$ and ordinals.
\end{lem}

In the ground enumerate all starting conditions together with the desired words.
For each such input build a tree allowing arbitrarily large choices of the two
ordinals at every step. Only the lower bounds on legal choices have to be
dominated. The section of the table in \eqref{eq:read} is selected by an ordinal
and the table itself does not use this enumeration.
\begin{proof}
In $V$ enumerate all $(q,x)$ with $q\le p$ and $x\in A$ by $\nu<\mu$, with
repetitions allowed. Indeed the size of the Cohen forcing is at most
$(2^\la)^\la=2^\la$. For each $\nu$ start the empty history at $q$. Attach a
condition $r$ to every legal history $u$ of length $j<\la$. At a limit take the
union along the history. Let $H([0,\nu],u)$ strictly bound all $h$-coordinates
used by $r$, and take it positive. For every $b\ge H([0,\nu],u)$ choose an
extension $r_b\le r$ deciding $\dot F(b)=v_b$. Put $H([1,\nu,b],u)=v_b+1$.

For $t\ge H([1,\nu,b],u)$ use $r_b$ as the next condition if $j\notin x$. If
$j\in x$, extend $r$ itself by zeros on unassigned $h$-coordinates below $t$. The
previous ones have order type at most $b$, so this forces $f_h(b)\ge t$. In the
zero case $F(b)<t$ is forced. In both cases $f_h(b)\le F(b)$ is still forced. All
choices are made in $V$ on a set of histories, with dummy values at unused
arguments. At the final step or limit the length $\la$ is still less than
$\delta$.

Precisely, at history $u$ the table recursion chooses
\[
     b=d^*([0,\nu],u),\qquad t=d^*([1,\nu,b],u),
\]
and appends $(b,t)$. This recursion in $V$ follows legal moves for every $\nu$.
For each fixed $x$, every $q\le p$ consequently has a strengthening forcing
\eqref{eq:read} with some index $\nu$. This is a dense test in $V$ for that fixed
table. Every actual ground table dominating $H$ has this property. No decision of
the eventual table by $p$ is asserted or needed.
\end{proof}

\begin{thm}[Common reading]\label{t:read}
Assume \eqref{eq:star}. If $\Y$ is as in Lemma~\ref{l:common}, then for every
$x\in A$ there is a partial ordinal-definable map $R$ such that
\[
      R(h)=x,\qquad R(y)\subseteq x\quad(y\in\Y).
\]
Here $R$ is defined on all members of $\Y$. Moreover $A\subseteq K^B_{\Y}$.
\end{thm}
\begin{proof}
Put $F(\xi)=\sup_{y\in\Y}f_y(\xi)$. This is ordinal-valued below $\delta$ by
regularity in $B$. Take a name and a condition in $G$ forcing its type and the
bound on $f_{\dot h}$. Obtain $H$ from Lemma~\ref{l:choices}, then $w,d$ from
\eqref{eq:star}. Fix a rank definition for $d$ using $w$ and ordinal data. Use
Lemma~\ref{l:common} to put $w$ into a common $S$ read at a single $\beta$.

Vary the argument in that definition over $S$, keeping all unique outputs of the
indicated function type. There are at most $\la$ outputs. All are in $V$ by the
top test. Their collection is also in $V$ because the relation between an input
word and its output graph is uniformly given in the ground by the forcing test,
including validity, and $S\in V$. Equivalently, the outputs are members of a
fixed old function set and a short list of them is old. Their pointwise supremum
$d^*$ is in $V$, is $\delta$-valued and dominates $d$, hence $H$. This is where
the requirement that the second move be allowed to depend on the first, and that
both moves tolerate enlargements, enters the proof.

Apply \eqref{eq:read} with this ground function and the prescribed $x$. On input
$y$ compute the initial set at $\beta$, repeat the same definition and supremum,
and form the table by the displayed recursion in Lemma~\ref{l:choices}. Use the
selected index $\nu$ and return $\{j<\la:f_y(b_{\nu j})\ge t_{\nu j}\}$, leaving
the rule undefined on invalid inputs. All the named data besides the argument are
ordinals. In particular neither $w$ nor $S$ nor a choice of ground is a parameter
of this rule. The table is common to all $y\in\Y$. The two equalities in
\eqref{eq:read} give the required conclusions. Finally
$x=\bigcup_{y\in\Y}R(y)$ is an ordinal set definable from $\Y$ and ordinals.
\end{proof}

\begin{cor}[Small covers and prescribed heights]\label{c:small}
Suppose $\la$ is exacting in $V$ and \eqref{eq:star} holds. The following apply to
the designated factor $h$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every small $Y\ni h$ has $A\subseteq K^B_Y$ and fails invariance. If
$V=L[a]$, $a\subseteq\la$, then $V[h]\subseteq K^B_Y$. For a full generic
generating $B$ this gives $K^B_Y=B$.
\item No family of at most $\la$ small predicates containing $h$ serves all
sufficiently high ranks, even if $h$ need not lie in the domain of the witnessing
map.
\item These conclusions transfer to an object $z$ with $h\in\OD^B(z)$ and to a
finite list without repetitions whose unordered set defines $h$ with ordinals,
for simultaneous marking of the entries.
\end{enumerate}
\end{cor}
\begin{proof}
For (i) trim $Y$ to the universal subsets of $\delta$ and apply
Theorem~\ref{t:read}. The resulting words include a code of a strictly increasing
cofinal map $\omega\to\la$, by ground ordinal pairing. This contradicts the
regularity required for invariance. In the constructible case the parameter model
contains $a$, hence $V$. To recover $h$ itself take for each other universal
member a coordinate of disagreement with $h$ and record the correct bit there. A
list of at most $\la$ such tests is in $V$ by closure, hence in $K^B_Y$. It
isolates $h$ in the trimmed family. Substitution gives $h\in K^B_Y$ and then
$V[h]\subseteq K^B_Y$.

For (ii) take the union of the proposed predicates before trimming. Use as $x$ the
code of the graph of a strictly increasing cofinal $c:\omega\to\la$. In the
preceding reading rule require a universal input and retain only outputs which
code a total graph of this kind. On the entire union every successful output is
exactly $c$, since a total graph contained in the graph of $c$ is that graph. At
this point all ordinal parameters have been chosen. Use arbitrarily large limit
ranks fixing them, including the rank of the set definition for the rule, as in
Section~\ref{s:names}. At any such rank the target asserts the existence of a
marked successful input, witnessed by $h$. Expanded elementarity supplies one in
the source. By pure inclusion and trace membership, that argument and its image
both lie in the union and are successful. Their outputs agree, so the low map
fixes $c$, which is impossible.

For (iii) evaluate the prescribed rank definition on the elements of $Y$, or on
all distinct tuples of the indicated finite length from $Y$ after forming their
unordered sets. Keep only valid universal outputs. This family is small, contains
$h$ and is definable from $Y$ with ordinal parameters. Apply (i) and substitution.
For the family assertion apply the same procedure to the union and use the
existential formula for a marked input, or for finitely many distinct marked
inputs, followed by the two decoders. No membership of the designated objects in
the source was assumed.
\end{proof}

\begin{rem}[Extent of the hypothesis]
The domination of $H$ in this proof need only hold for one such tree of responses
for the proposed $\dot F$ and condition. In particular a counterexample to the
small-cover conclusion would yield a ground $H$ for which no function of the
indicated type definable in the extension from any word and ordinals is a
pointwise bound. The condition $2^\la=\delta$ by itself counts histories. It
supplies neither an ordinal definition of their ground bounds nor a code for those
bounds by a word.
\end{rem}

\subsection{Consequences for Cohen extensions}

\begin{cor}[The constructible ground]\label{c:lower}
Under the hypotheses of Theorem~\ref{B}, the extension $B$ satisfies
$\neg G_\la(\la)$ and $C_\delta(\la)$, with the conclusions about small sets
stated in that theorem. Each $X_s$ in Theorem~\ref{t:array} has
$K^B_{X_s}=\HOD^B$.
\end{cor}
\proofstart{B}
\begin{proof}[Proof of Corollary~\ref{c:lower} and Theorem~\ref{B}]
Each $g_s$ is a full generic over this same ground, so Corollary~\ref{c:small}
applies using it as the presentation of the extension. For the common upper bound
let $e$ consist of all bounded modifications of the original generic. Bounded
flips fix its canonical name and make any two conditions compatible.
Lemma~\ref{l:fixed} gives $E^B(\la;e)$. Write $g$ for this generic. Every word
occurs in it, so $a\in\HOD^B(g)$. As $B=L[a,g]$, this gives $B=\HOD^B(g)$. For any
object vary the argument of a rank definition from $g$ over $e$, retaining unique
outputs. This yields an invariant cover of size at most $|e|=\delta$. Finally
$V=L(A)$ over the transitive base $A$ in $B$, since $A$ is unchanged and $a\in A$.
Hence $\HOD^V\subseteq\HOD^B$ by relativization and heredity, and the opposite
inclusion follows from the top test. Use Theorem~\ref{t:array}. This proves
Theorem~\ref{B}.
\end{proof}

The next example separates failure of \eqref{eq:star} from the existence of a
small cover. It also explains why the assertion about $\HOD(Y)$ distinguishes a
full generic from a factor.

\begin{prop}[Decoding without domination over an intermediate ground]\label{p:two}
Let $W=L[a]$, $a\subseteq\la$, satisfy $E(\la)$. Take two mutually Cohen-generic
subsets $k,h$ of $\delta$ over $W$ and put $V=W[k]$, $B=V[h]$. Then $V$ is an
exacting ground with $2^\la=\delta$ and $2^\delta=\delta^+$. For $V\subset B$,
\eqref{eq:star} fails, yet every small $Y\ni h$ in $B$ has $W[h]\subseteq K^B_Y$,
and at most $\la$ small predicates cannot serve $h$ at all sufficiently high
ranks. In fact the inclusion can be equality.
\end{prop}
\begin{proof}
The first extension is covered by Corollary~\ref{c:lower}. It has the form $L[b]$
for $b\subseteq\delta$, by coding $a,k$ together. Condensation above this predicate
gives the arithmetic at $\delta$ as in Lemma~\ref{l:star}. Every word in $B$
belongs to $W$. Every function of the type in \eqref{eq:star} definable in $B$ from
such a word and ordinals is in $W$ by homogeneity of the product over $W$. Here
$\mu=\delta$ and the histories are unchanged. But in $V$ one can prescribe
\[
      H([0,\nu],\varnothing)=f_k(\nu)\qquad(\nu<\delta)
\]
and use zero elsewhere. No $\delta$-valued function in $W$ bounds this row. Given
such a function and a condition, take $\nu$ above the coordinates mentioned, and
fill zeros through its proposed bound at $\nu$. This proves failure of
\eqref{eq:star} for the indicated ground.

Apply Corollary~\ref{c:small} instead to the full product over $W$, using $h$ as a
factor. This yields the asserted inclusion and the obstruction for families of
predicates. For $Y=\{h\}$ the reverse inclusion $K^B_Y\subseteq W[h]$ follows by
homogeneity of the remaining $k$-forcing over $W[h]$ with $h$ checked. In
particular the parameter model of this singleton is strictly below $B$.
\end{proof}

\section{Consistency strength}\label{s:strength}

Let $\Phi(z)$ assert that at most $\la$ small predicates containing $z$ suffice for
all sufficiently high ranks. We prove Theorem~\ref{C} with $\neg\Phi(\{X,X'\})$ for
each pair, also for separate marking. The first of the two lemmas below makes a
finite sequence of cuts simultaneously for the proposed family. The second one
passes from a small family of well-orders to a constructible ground.

\begin{lem}[Finite cuts for a family of predicates]\label{l:cuts}
Suppose $B=\HOD^B(z)$ and $\Phi(z)$ holds in $B$. If $A_0$ is nonempty ordinal
definable with $|A_0|<\la^{+\omega}$, then every member of $A_0$ belongs to a small
invariant subset of $A_0$. The same is true if $z$ is an unordered pair and the
assumed predicates mark its two entries separately.
\end{lem}
\begin{proof}
Fix $x\in A_0$. Choose one system $w$ assigning a bijection from $|a|$ onto $a$ to
each nonempty $a\subseteq A_0$. It is definable from $z$ and ordinals. Vary that
rank definition over the union of the proposed predicates, using all unordered pairs
from the union in the separate case. Keep only valid systems. This gives a small
collection $\mathcal W$ including $w$. The collection need not be fixed by any
witness.

Starting from $A_0$, while $|A_i|>\la$, take a common initial image
$A_{i+1}=u(A_i)[\beta_i]$ for all $u\in\mathcal W$, including $x$ and with
$\beta_i<|A_i|$. This is possible by intersecting clubs for the comparison
permutations, since the current size is a regular finite successor of $\la$. The
cardinality drops, so only finitely many indices are used. If $A_0$ is already small
it is invariant by exactingness, which follows by restricting witnesses at suitably
coded heights.

For the other case code the indices and the fixed definition data into arbitrarily
high ranks after the family has been specified. Some predicate works there. In the
target there is a marked argument producing a valid system, or two distinct marked
arguments doing so. Pull this assertion to the source. Pure elementarity of
inclusion and actual trace membership put both the argument and its image among the
tested inputs. The finite computation from either system gives exactly the same last
set. Thus the last set is in the domain and fixed. Include any requested lower height
among the coded ordinals and restrict, proving invariance. This reasoning does not
use a fixed representative for the union.
\end{proof}

\begin{lem}[Reduction to a constructible ground]\label{l:reduce}
If there is a small nonempty invariant family of well-orders of $D$, there is an inner
model $V_0=L[a]$, $a\subseteq\la$, with the same $V_\la$, in which there is a small
nonempty invariant family of words $P$ such that $V_0=L[b]$ for every $b\in P$. In
particular $V_0$ satisfies $C_\la(\la)$.
\end{lem}
\begin{proof}
Write $Q_0$ for the given family. For each $w\in Q_0$ choose definably from $w,Q_0$ a
surjection $q_w:\la\to Q_0$. Indeed a list of at most $\la$ pairs of members of $D$
separates the orders, by taking a disagreement for each distinct pair of orders. A
list of those tests together with the list of the answer patterns of the orders, with
repetition, has a single code in $D$, using finite tags and indices below $\la$. Take
the $w$-least code passing the test that the patterns identify unique orders and
enumerate $Q_0$. Also take the $w$-least low code for a bijection of $\la$ with
$V_\la$ and a cofinal $\omega$-sequence in $\la$. Code the induced membership relation
and this sequence as $p^0_w\subseteq\la$. By fixed ordinal pairing put
\[
  p^{n+1}_w=\{\pair{\xi,\eta}:\xi<\la,\ \eta\in p^n_{q_w(\xi)}\},\qquad
  a_w=\{\pair{n,\eta}:\eta\in p^n_w\}.
\]
The family $P=\{a_w:w\in Q_0\}$ is invariant by substitution. From each $a_w$ the
columns give a surjection onto $P$ by reading every successor row. Thus all $L[a_w]$
coincide, this common model $V_0$ contains $P$ and sees it small, and $V_0$ is
definable from $P$. Collapse of the initial relation gives the original $V_\la$, and
$V_0$ has a cofinal sequence.

A nonempty test in $V_0$ definable there from $P$ and ordinals is externally definable
from $P$ and ordinals. Apply the external test, obtaining two members in $V_0$ and an
elementary map between their expansions. To obtain such a map inside $V_0$, take there
increasing rank cutoffs cofinal in $\la$ above a prescribed moved ordinal. Form the
tree of coherent finite restrictions preserving the full truth tables on their domains
and the prescribed movement. Each external restriction belongs to $V_\la$ by the rank
bound on its range. A well-founded rank in $V_0$ would preclude that external branch,
so there is an internal branch and hence the desired map. This proves $E^{V_0}(\la;P)$.
Inside $V_0$ every object has a constructible index relative to one member of $P$.
Varying that member over $P$ gives the required small invariant cover.
\end{proof}

\proofstart{C}
\begin{proof}[Proof of Theorem~\ref{C}]
From $E(\la)$ use the case $T=L(D)$ of Theorem~\ref{t:array}, so $B=L(D)[g]$ and
$B=\HOD^B(g)$. We have $2^\la=\delta$. The transitive closure of $\{D,g\}$ has size
$\delta$, so $B=L[b]$ for a code $b\subseteq\delta$. Indeed collapse gives $D,g$ and
then all of $L(D)[g]$. Condensation above the predicate, as in Lemma~\ref{l:star} with
$\delta$ in place of $\la$, gives $2^\delta=\delta^+$. The orbit of bounded changes
gives $C_\delta(\la)$ as in Corollary~\ref{c:lower}, using the top-condition argument
over $L(D)$.

If the pair conclusion about predicates holds throughout this family we are done.
Otherwise some unordered pair, with parameter model $B$, has a family of predicates in
one of the two senses of Lemma~\ref{l:cuts}. Apply that lemma to the well-orders of
$D$, a family of size at most $2^\delta=\delta^+$. Lemma~\ref{l:reduce} supplies $V_0$
with generators. Over $V_0$ take a fresh Cohen extension. Corollary~\ref{c:lower} gives
the required family, including the predicate assertion.

The new universe is again constructible from a subset of its $\delta$ by combining $a$
and the generic, so the two arithmetic equalities hold. The cardinal $\delta$ is
recomputed in this second construction. In either case a common small invariant cover
would give the forbidden fixed predicate at all large heights.

The case distinction is first-order in the first extension. The forcing theorem and
relativization to inner models formalize both cases without assuming a transitive set
model. The converse is immediate.
\end{proof}

\begin{cor}[Changing the ground]\label{c:change}
Over $\ZFC$, the existence of a cardinal $\la$ satisfying $C_\la(\la)$ is
equiconsistent with the existence of such a cardinal at which $\Add(\la^+,1)$ forces
$C_{\la^+}(\la)\wedge\neg G_\la(\la)\wedge\neg C_\la(\la)$. The existence of an exacting
cardinal is equiconsistent with that of an exacting $\la$ for which this forcing forces
that the generic has no small invariant cover.
\end{cor}
\begin{proof}
Apply Lemma~\ref{l:reduce} to a small invariant cover of a well-order of $D$, trimmed to
well-orders, then apply the preceding results. Conversely the specified ground has the
diagonal principle.

For the final equiconsistency start from any exacting ground. If its Cohen forcing
forces the failure of small invariant coverage for the canonical generic, this suffices.
Otherwise pass to an extension with such a cover. Every word is a block of the generic.
Using a low membership code first, a well-order of $D$ is therefore definable from this
generic and ordinals. To obtain it, enumerate the words by first occurrence and decode
subsets of $V_\la$ using the recovered enumeration. Vary the same definition over the
small invariant cover, retaining only well-orders of $D$. This gives the hypothesis of
Lemma~\ref{l:reduce}. Over its inner model the first construction applies. Again the
ground in the conclusion may differ from the starting universe.
\end{proof}

\section{Related constructions and open questions}\label{s:questions}

For the related successor bound in $L(V_{\la+1})[g]$ under I0, see
\cite[p.~10, footnote 1]{GB}. The finite construction also recalls the Cohen examples of
Fuchs, Hamkins and Reitz \cite[Observations 35--36]{FHR} and their extensions
\cite{HHKVW,HWZ}. There the full family prevents amalgamation of generic extensions. Here
all parameters live in one extension and the obstruction concerns its elementary
embeddings.

\begin{ques}\label{q:one}
Does $\Add(\la^+,1)$ destroy $C_\la(\la)$ over every ground satisfying it? Can the generic
itself belong to a small invariant set over any exacting ground?
\end{ques}

If more than $2^\la$ Cohen subsets of $\la^+$ are added, the analogue of the first question
has a positive answer over every ground, by \cite[Theorem C]{IG}. The proof there finds a
Cohen subset which does not occur in a name for part of a ground of the extension. This
is not possible when only one subset is added. The result does not decide whether a
prescribed one of the Cohen subsets has a small invariant cover.

A positive instance of the second question yields an inner model with $C_\la(\la)$ by the
last proof. It must violate \eqref{eq:star} by Corollary~\ref{c:small}.
Proposition~\ref{p:two} shows why this violation is insufficient.

\begin{ques}
What is the consistency strength of an exacting $\la$ in a universe $L[a]$ with
$a\subseteq\la$? Does exactingness alone suffice for this consistency assertion?
\end{ques}

\begin{ques}
Over every exacting ground, can one choose the family in Theorem~\ref{A} to consist of
subsets of $\Pow(\la)$?
\end{ques}

\end{document}